\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=29mm,vmargin=25mm,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,dsfont,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Failure of weak type (1,1) for polynomial maximal averages},
  pdfauthor={Tongjin LI},
  pdfsubject={Unbounded weak type (1,1) constants on the integers},
  pdfkeywords={polynomial averages, maximal inequalities, prime numbers, exponential sums}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\one}{\mathds{1}}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\F}{\mathbb F}
\newcommand{\m}{\mathfrak m}
\newcommand{\A}{\mathbf a}
\newcommand{\cost}{\mathfrak c}
\newcommand{\card}{\#}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\title[Polynomial maximal averages]{Failure of weak type $(1,1)$\\for polynomial maximal averages}

\author{Tongjin Li}

\AddToHook{cmd/@settitle/before}{\large}
\AddToHook{cmd/@settitle/after}{\normalsize}

\begin{document}
\raggedbottom
\setlength{\emergencystretch}{1.6em}
\begin{abstract}
We use AI to solve the polynomial problem arising from Buczolich and Mauldin's
theorem on squares. As predicted by LaVictoire, every polynomial in
$\Z[X]$ of degree at least two generates a persistently universally
$L^1$-bad sequence. More generally, if $P$ is an integer-valued
polynomial of degree at least two, both $P(k)$ and $P(p_k)$ have this
property, where $p_k$ is the $k$th prime. For every infinite set of
averaging lengths, the corresponding maximal operators on $\Z$ fail to
be of weak type $(1,1)$. Both conclusions remain valid after
restricting the indices to any set of positive lower density. The proof
combines a Poisson covering argument with local estimates that retain
the multiplicities of polynomial values.
\end{abstract}
\subjclass[2020]{Primary 42B25. Secondary 11L05, 11T23.}
\keywords{Polynomial averages, weak type $(1,1)$, prime numbers, exponential sums}
\maketitle

\section{The main result}\label{sec:main}

For an integer sequence $\A=(a_k)_{k\ge1}$ and an infinite set
$S\subseteq\N=\{1,2,\ldots\}$, define
\[
 A_n f(x)=\frac1n\sum_{k=1}^n f(x+a_k),\qquad
 A^*_S f(x)=\sup_{n\in S}|A_n f(x)|.
\]
We write $C_S(\A)$ for the best weak type $(1,1)$ constant of the
maximal operator $A^*_S$ on $\Z$, with $C_S(\A)=\infty$ if no finite
constant exists.

\begin{theorem}\label{thm:polynomial}
Let $P\in\Q[X]$ have degree $d\ge2$ and satisfy $P(\N)\subseteq\Z$.
Let $p_k$ denote the $k$th prime. For every infinite $S\subseteq\N$
and each of the sequences $a_k=P(k)$ and $a_k=P(p_k)$, there is
no finite constant $C$ for which the weak type $(1,1)$ maximal inequality
\[
 t\,\card\{x\in\Z:A^*_S f(x)>t\}\le C\norm f_{\ell^1(\Z)}
\]
holds for all $f\in\ell^1(\Z)$ and all $t>0$.
Equivalently, $C_S(\A)=\infty$ in both cases.
The same conclusion holds for $a_k=P(j_k)$ and $a_k=P(p_{j_k})$
whenever $j_1<j_2<\cdots$ are positive integers and
\begin{equation}\label{eq:indices}
             \liminf_{\substack{N\to\infty\\N\in S}}\frac{j_N}{N}<\infty .
\end{equation}
\end{theorem}

The indices $j_k$ select the terms and $S$ selects the lengths.
The lower and upper densities of $J=\{j_1,j_2,\ldots\}$ are
$\liminf_N N/j_N$ and $\limsup_N N/j_N$, respectively, by counting
between successive elements of $J$. Thus positive lower density
implies \eqref{eq:indices} for every infinite $S$, and positive
upper density suffices for $S=\N$.

Positive upper density alone need not imply \eqref{eq:indices}
for a prescribed $S$. For example, let $M_1=2$, $M_{i+1}=M_i^3$
and $J=\bigcup_{i\ge1}([M_i,2M_i)\cap\N)$. Its upper density is at
least $1/2$, but for $N_r=1+\sum_{i\le r}M_i$ we have
$j_{N_r}=M_{r+1}$. Thus $j_N/N\to\infty$ along $S=\{N_r:r\ge1\}$.

\step{The ergodic problem}
A sequence $\A$ is \emph{universally $L^1$-bad} if for every ergodic
measure-preserving transformation $T$ of a nonatomic probability space
there exists $f\in L^1$ for which the averages
$N^{-1}\sum_{k=1}^N f(T^{a_k}x)$ diverge on a set of positive measure.
We assume that $T$ is invertible when negative iterates occur.
The sequence is \emph{persistently universally $L^1$-bad} if this
holds along every infinite set $S$ of lengths. The function may
depend on $\A$, $T$ and $S$.

Buczolich and Mauldin~\cite[Theorem~1]{BM} proved universal
$L^1$-badness for the squares. LaVictoire~\cite[Theorem~1.1 and
Corollary~1.2]{LaVictoire} proved persistent universal $L^1$-badness
for the powers $k^d$ ($d\ge2$) and the primes. He predicted the
same for every polynomial in $\Z[X]$ of degree at least two
\cite[final remark of Section~3]{LaVictoire}.

Buczolich~\cite[Theorem~2]{Buczolich} proved universal $L^1$-badness
for all quadratics with integer coefficients. Buczolich and
Eisner~\cite[Introduction]{BE} later highlighted the unweighted
problem for general polynomials in $\Z[X]$ of degree at least three.

Mousavi~\cite[Theorem~1.5(i)]{Mousavi} proved persistent universal
$L^1$-badness for prime squares and asked about nonmonomial polynomials
at integer and prime arguments~\cite[p.~5]{Mousavi}.
Corollary~\ref{cor:bad} confirms LaVictoire's prediction and answers
Mousavi's two questions on persistent universal $L^1$-badness in
degree at least two. In each case a nonnegative $L^1$ function
gives an infinite limsup almost everywhere.

\step{The obstruction from varying multiplicities}
LaVictoire's condition~\cite[(3.5)]{LaVictoire} requires a uniform
lower bound for the limiting frequency of each residue in certain sets
$\Lambda_Q$, relative to $1/|\Lambda_Q|$.
We illustrate the difficulty for the full image sets when
$P(X)=X^3+X$. For $p>3$ and $x\in\F_p$ we have
\[
 P(y)-P(x)=(y-x)(y^2+xy+x^2+1).
\]
The quadratic factor has discriminant $-3x^2-4$. For the quadratic
character $\chi$ on $\F_p$, extended by $\chi(0)=0$, we have
$\sum_x\chi(-3x^2-4)=-\chi(-3)$. Indeed, for $a\ne0$ the equation
$(x-y)(x+y)=a$ has $p-1$ solutions, so $\sum_x\chi(x^2-a)=-1$.
Apart from at most four inputs where the discriminant or $P'(x)$
vanishes, the fibre over $P(x)$ has size one or three according as
the discriminant is a nonsquare or a square. Each case accounts
for $p/2+O(1)$ inputs. Dividing by the fibre sizes gives
$|P(\F_p)|=2p/3+O(1)$.

Write $G_Q=\Z/Q\Z$, with uniform probability $\m_Q$.
For a product $Q$ of distinct sufficiently large primes, choose a
residue with just one preimage at each prime. The resulting residue
modulo $Q$ has frequency $1/Q$ along $P(k)$. Its frequency relative
to the uniform mass on the full image is
\[
 \frac{|P(G_Q)|}{Q}
   =\prod_{p\mid Q}\left(\frac23+O\left(\frac1p\right)\right)
   \longrightarrow0
\]
as the number of prime factors grows. Thus the choice
$\Lambda_Q=P(G_Q)$ fails the required lower bound on these products.

\step{Outline of the proof}
Proposition~\ref{prop:local} combines decay of the nonconstant
Fourier multipliers with an approximation to the indicator of a
rare event. For translated powers we estimate intersections of
translates of the image. In the general case, \eqref{eq:critical}
separates regular and critical inputs modulo $p^2$, retaining all
multiplicities. The critical classes produce the rare event.
To control the regular classes on the same scale we need several
complete sums to be small simultaneously. Section~\ref{sec:sums}
first obtains cancellation for the leading monomial and then
transfers it to $P$ by varying a parameter in its homogenisation.

Section~\ref{sec:poisson} constructs covers of arbitrarily small
cost $m>0$ on products of Poisson spaces. In Section~\ref{sec:transfer}
we realise each cover on a sequence of cyclic groups $G_Q$.
For each $Q$ we obtain a single nonnegative function $g$ and a finite
nonempty set $F\subset S$ such that
\[
 \int g\,d\m_Q\longrightarrow m,\qquad
 \m_Q\{\max_{N\in F} A_Ng>t\}\longrightarrow1\quad(0<t<1).
\]
Here $A_N$ acts by translation modulo $Q$. Periodic extension gives
$C_S(\A)\ge1/m$. Section~\ref{sec:ergodic} uses the same finite
construction and first hitting times to prove divergence.

\section{Poisson covers of arbitrarily small cost}\label{sec:poisson}

Let $X_r$ be independent Poisson variables of means $\lambda_r>0$
for $1\le r\le D$. Write $X_{>i}$
for $(X_{i+1},\ldots,X_D)$ and $P_{i+1:j}$ for integration in the
variables $X_{i+1},\ldots,X_j$ alone, with $P_{i+1:i}$ the identity.
For $a\ge0$ put
\[
 L_a(X_r)=e^{-a\lambda_r}(1+a)^{X_r}.
\]
Thus $\E L_a(X_r)=1$. At position $i$ take a finite sum $h_i$ of terms
\begin{equation}\label{eq:terms}
 \prod_{r\le i}L_{a_r}(X_r)\,b(X_{>i}),
 \qquad a_r\ge0,\qquad 0\le b\le\|b\|_\infty<\infty .
\end{equation}
The parameters and the function $b$ may differ from term to term.
An empty sum is zero and a function of the empty tuple is constant.
Define
\begin{equation}\label{eq:values}
 V_j=\sum_{i\le j}P_{i+1:j}h_i,\qquad
 M=\max_{1\le j\le D}V_j,\qquad U=V_D,\qquad
 m=\sum_{i=1}^D\E h_i=\E U .
\end{equation}
We call $m$ the cost and $U$ the terminal value. A \emph{cover}
satisfies $M(x)\ge1$ for every $x\in\{0,1,\ldots\}^D$.
This is equivalent to almost sure coverage since every such $x$
has positive probability. In particular $1\le\E M\le Dm$.

\begin{proposition}\label{prop:cost}
There are covers of arbitrarily small cost.
\end{proposition}
\begin{proof}
\emph{Two modifications.}
At fixed cost $m$ we can concentrate $U$ arbitrarily closely
around $m$ in probability. Concatenate $2^b$ independent copies
and append $b$ Poisson variables of mean $\log 2$. Their zero
indicators select a copy uniformly. Multiply each term of each
copy by the indicator that this copy is selected, taking $a_r=0$
on unused earlier coordinates. Throughout the selected copy its
indicator is one. At the end the indicators have been integrated
out, so the terminal value is the mean of the $2^b$ independent
terminal values. This proves the assertion by the law of large numbers.

Also, if $M\ge1$ off an event $F$, insert a new first coordinate
and put the term $\one_F$ there with prefix factor one. This
covers $F$ at additional cost $\PP(F)$.

\step{Parameters}
Suppose the infimum $\cost$ of the costs is positive. The constant
one gives $\cost\le1$. Choose $1-\cost<\beta<1$. For small $c>0$
we have $e^c<1+c/\beta$. Choose $0<\delta<1$ so that
\[
 D_0=1-\delta+c/\beta>e^c,\qquad
 (1-\delta)(\beta+\cost)>1 .
\]
Take $H>1+c/\beta$ so large that $\beta H\ge1$ and
\begin{equation}\label{eq:room}
 \rho=e^{-D_0/H}+\frac{e^c}{H}<1,\qquad
 (1-\delta)\left(\beta+\cost
       \left(1-\frac{1+c/\beta}{H}\right)\right)>1 .
\end{equation}
Indeed, $H(1-\rho)\to D_0-e^c>0$. Fix a cover of cost $m$ with
$\rho m<\cost$. Adding arbitrarily small positive constants to
the functions $h_i$ if needed, we may assume $m_i=\E h_i>0$ for all $i$
while retaining this strict inequality. Fix $\epsilon>0$ with
$\rho m+\epsilon<\cost$.

\step{Construction}
Use $n$ independent copies $(X_{i,k},h_{i,k})_{i=1}^D$,
$1\le k\le n$, arranged by position. Insert independent blocks
$\mathcal L,\mathcal R_i$ and single coordinates $G_k,Y_i$ in the order
\[
 \mathcal L,\ G_1,\ldots,G_n,\quad
 \underbrace{X_{1,1},\ldots,X_{1,n},\mathcal R_1,Y_1}_{\text{group }1},
 \ \ldots,\
 \underbrace{X_{D,1},\ldots,X_{D,n},\mathcal R_D,Y_D}_{\text{group }D}.
\]
Use the first modification above in each block. In $\mathcal L$
take the given cover and in each $\mathcal R_i$ scale it by $1/m$.
The respective costs are $m$ and one, and the maxima are at least
one and $1/m$. Write $U_{\mathcal L}$ and $U_i$ for the resulting
terminal values. Set
\[
 A=n\beta H,\qquad G_k\sim\Pois(c/A),\qquad
 p_i=\frac{(1-\delta)m_i}{mH},\qquad
 Y_i\sim\Pois(-\log p_i).
\]
Write $B_i=\{Y_i=0\}$, so that $\PP(B_i)=p_i$.

Multiply all the terms of $\mathcal L$ by $\one_E$, where
\[
 E=\{G_1=\cdots=G_n=0\}\cap\bigcap_i B_i^c.
\]
Multiply every term of $\mathcal R_i$ by
\begin{equation}\label{eq:mult}
 Z_i=\frac{\one_{B_i}}{Hp_i}\,\frac1n
              \sum_{k=1}^n A^{G_k}h_{i,k}.
\end{equation}
Only these two types of terms are used.

These terms have the form \eqref{eq:terms}. In each summand of
$Z_i$ the prefix factors of $h_{i,k}$ precede $\mathcal R_i$,
as does $A^{G_k}=e^{c(1-1/A)}L_{A-1}(G_k)$. The bounded suffix of
$h_{i,k}$ and $\one_{B_i}$ follow the block. The event $E$ uses only
coordinates after $\mathcal L$. Independence gives the total cost
\begin{align*}
 m\PP(E)+\sum_i\E Z_i
 &=m e^{-c/(\beta H)}\prod_i(1-p_i)
       +\frac mH e^{c(1-1/A)}\\
 &\le m\left(e^{-D_0/H}+\frac{e^c}H\right)=\rho m,
\end{align*}
because $\sum_i p_i=(1-\delta)/H$.

\step{Coverage}
By the law of large numbers at the finitely many positions $i$,
choose $n$ large and then concentrate the terminal values in the
blocks so that off a set of probability less than $\epsilon$,
\begin{equation}\label{eq:typical}
 U_{\mathcal L}\ge(1-\delta)m,\quad U_i\ge1-\delta,\quad
 \frac1n\sum_{k=1}^n h_{i,k}\ge(1-\delta)m_i\quad(1\le i\le D).
\end{equation}
All integrations use the original product measure. We apply
\eqref{eq:typical} only to the resulting functions pointwise.

On $E$ the initial block gives the required maximum.
If $B_i$ occurs, $Z_i$ is unchanged while we pass through
$\mathcal R_i$, since it uses no variables of that block. Hence
the maximum there is at least
\[
 \frac{Z_i}{m}\ge \frac{(1-\delta)m_i}{mHp_i}=1.
\]

It remains to consider the case in which all $B_i$ fail and
$G_k\ge1$ for some $k$.
Consider each fixed $j$ before choosing a copy.
At the end of group $j$, the contribution from the blocks
$\mathcal R_1,\ldots,\mathcal R_j$ is
\[
 C_j={}\frac1{nH}\sum_{l=1}^n A^{G_l}
     \sum_{i\le j} U_i P^{(l)}_{i+1:j}h_{i,l}.
\]
Indeed, at the end of $\mathcal R_i$ we have $U_iZ_i$. Passing
$Y_i$ integrates $\one_{B_i}/p_i$ to one even on $B_i^c$.
The factor $A^{G_l}$ is retained, and the only variables of copy $l$
integrated out of $h_{i,l}$ are $X_{i+1,l},\ldots,X_{j,l}$.
In particular, no integration here is conditional on the choice
of a copy or a position. These identities hold simultaneously for
all $j$. Now fix $k$
with $G_k\ge1$ and choose $j$ with $V_j^{(k)}\ge1$ in that copy.
Keeping just the $k$th summand and using \eqref{eq:typical} gives
\begin{equation}\label{eq:second-use}
 C_j\ \ge\ \frac{A(1-\delta)}{nH} V_j^{(k)}
 \ \ge\ \beta(1-\delta).
\end{equation}

At the same position, all the $G_l$ and the first $j$ groups have
been integrated out of $\one_E$. The later events $B_i$ all fail.
Thus the initial block contributes
\[
 U_{\mathcal L} e^{-c/(\beta H)}\prod_{i\le j}(1-p_i)
 \ge (1-\delta)m\left(1-\frac{1+c/\beta}{H}\right).
\]
Adding \eqref{eq:second-use} and using $m\ge\cost$ and
\eqref{eq:room} gives a value greater than one.
Covering the exceptional event as above now gives a cover of cost
at most $\rho m+\epsilon<\cost$, a contradiction.
\end{proof}

\section{From local averages to the maximal inequality}\label{sec:transfer}

Fix $P$, $S$ and $(j_k)$ as in Theorem~\ref{thm:polynomial}, with
$j_k=k$ for the original sequences. Write $a_k=b_{j_k}$, where
$b_l=P(l)$ or $P(p_l)$. Throughout, $q$ is coprime to a common
denominator of the coefficients of $P$. Let $\nu_q$ be
the law of $P(t)$ for $t$ uniform on $J_q$, and put
\begin{equation}\label{eq:J}
 J_q=\begin{cases}G_q& (b_l=P(l)),\\G_q^\times&(b_l=P(p_l)),\end{cases}\quad
 K_qg(x)=\frac1{|J_q|}\sum_{t\in J_q}g(x+P(t)),\qquad
 \Pi_qg=\int g\,d\m_q .
\end{equation}
We use probability norms on finite groups. The following proposition,
proved in Section~\ref{sec:arithmetic}, contains the arithmetic input.

\begin{proposition}\label{prop:local}
For each $A\ge1$ there is an infinite family $\mathcal Q$ of
pairwise coprime moduli with
\begin{equation}\label{eq:mix}
                 \norm{K_q-\Pi_q}_{2\to2}\longrightarrow0 .
\end{equation}
There are sets $E_q\subseteq G_q$ of measure $\pi_q>0$ such that
\begin{equation}\label{eq:rare}
 \pi_q\to0,\qquad\sum_{q\in\mathcal Q}\pi_q=\infty,\qquad
 \m_q(E_q\triangle(E_q+1))=o(\pi_q).
\end{equation}
For each $q$ there is a nonnegative $u_q$ of mean one with
\begin{equation}\label{eq:local}
    \norm{K_qu_q-1-A(\one_{E_q}-\pi_q)}_2^2=o(\pi_q).
\end{equation}
All limits are taken as $q\to\infty$ in $\mathcal Q$.
\end{proposition}

\subsection{The distribution of the selected terms}
For finite $\mathcal I\subset\mathcal Q$ put
$G_{\mathcal I}=\prod_{q\in\mathcal I}G_q$ and
$\nu_{\mathcal I}=\bigotimes_{q\in\mathcal I}\nu_q$. Write
$\sigma_{N,\mathcal I}$ for the empirical law of
$(a_k\bmod q)_{q\in\mathcal I}$ over $1\le k\le N$, and
$|\sigma|_1=\sum_z|\sigma(z)|$.

\begin{lemma}\label{lem:tail}
There is an infinite $S'\subseteq S$ such that for every $\epsilon>0$,
after discarding finitely many moduli, every finite set $\mathcal I$
of the remaining moduli satisfies
\[
 \lim_{\substack{N\to\infty\\N\in S'}}
 |\sigma_{N,\mathcal I}-\nu_{\mathcal I}|_1<\epsilon .
\]
\end{lemma}
\begin{proof}
By \eqref{eq:indices}, $j_N\le C_0N$ on some infinite $S_0\subseteq S$.
For the original sequence $(b_l)$, the joint law modulo any fixed
$\mathcal I$ tends to $\nu_{\mathcal I}$ by the Chinese remainder
theorem and either periodicity or the prime number theorem in
arithmetic progressions modulo $\prod_{q\in\mathcal I}q$. Hence
for $N\in S_0$ and each $z\in G_{\mathcal I}$,
\[
 \sigma_{N,\mathcal I}(z)
 \le \frac{C_0}{j_N}\card\{l\le j_N:(b_l\bmod q)_{q\in\mathcal I}=z\}
 = C_0\nu_{\mathcal I}(z)+o_{\mathcal I}(1).
\]
Take a diagonal subsequence $S'\subseteq S_0$ on which all these
empirical laws of $(a_k)$ converge. Their limits $\sigma_{\mathcal I}$
are consistent and dominated by $C_0\nu_{\mathcal I}$. Put
\[
 w_{\mathcal I}=\frac{d\sigma_{\mathcal I}}{d\nu_{\mathcal I}},
 \qquad e(\mathcal I)=\int w_{\mathcal I}^2\,d\nu_{\mathcal I}\le C_0 .
\]
Choose a finite $\mathcal J$ with
$e(\mathcal J)>\sup_{\mathcal I}e(\mathcal I)-\epsilon^2$.
If $\mathcal I\cap\mathcal J=\varnothing$, the centred functions
$w_{\mathcal I}-1$ and $w_{\mathcal J}-1$ are orthogonal under
$\nu_{\mathcal I\cup\mathcal J}$. They are the conditional expectations
of $w_{\mathcal I\cup\mathcal J}-1$ on the respective coordinates.
Consequently
\[
 e(\mathcal I)-1\le e(\mathcal I\cup\mathcal J)-e(\mathcal J)
 <\epsilon^2 .
\]
Cauchy--Schwarz gives the assertion on discarding $\mathcal J$.
The discarded set is fixed, but the rate of convergence of
the empirical law may still depend on $\mathcal I$.
\end{proof}

\subsection{Approximating the Poisson factors}
The starting points in distinct groups are independent and uniform.
Let $\xi_q=\one_{E_q}$ and, for $0\le a\le A$, put
\[
 u_{q,a}=1-\frac aA+\frac aA u_q,\qquad Z_{q,a}=K_qu_{q,a}.
\]
Both functions are nonnegative of mean one.

\begin{lemma}\label{lem:poisson}
As $\min\mathcal I\to\infty$ and $\sum_{q\in\mathcal I}\pi_q\to\lambda>0$,
the law of $X_{\mathcal I}=\sum_{q\in\mathcal I}\xi_q$ tends to
$\Pois(\lambda)$ in total variation. For each fixed $a\in[0,A]$,
\begin{equation}\label{eq:product}
 \left\|\prod_{q\in\mathcal I} Z_{q,a}
       -e^{-a\lambda}(1+a)^{X_{\mathcal I}}\right\|_2\longrightarrow0 .
\end{equation}
\end{lemma}
\begin{proof}
We take total variation distance to be half the $\ell^1$ distance
between the two probability mass functions.
The total variation distance between a Bernoulli law of parameter
$\pi$ and $\Pois(\pi)$ is $\pi(1-e^{-\pi})\le\pi^2$.
Independent optimal couplings and Poisson additivity bound
the distance for the sum by
$\sum_{q\in\mathcal I}\pi_q^2+|\sum_{q\in\mathcal I}\pi_q-\lambda|$.
The first term is at most
$(\max_{q\in\mathcal I}\pi_q)\sum_{q\in\mathcal I}\pi_q=o(1)$,
and the second tends to zero by hypothesis.

Write $Z=Z_{q,a}$ and $T=(1+a)^{\xi_q}=1+a\xi_q$.
By \eqref{eq:local}, $Z=1+a(\xi_q-\pi_q)+R$ with
$\E R=0$ and $\E R^2=o(\pi_q)$.
By Cauchy--Schwarz,
$|\E(\xi_qR)|\le(\pi_q\E R^2)^{1/2}=o(\pi_q)$.
Expanding the three moments gives
\[
 \E Z^2=1+a^2\pi_q+o(\pi_q),\quad
 \E ZT=1+(a+a^2)\pi_q+o(\pi_q),\quad
 \E T^2=1+(2a+a^2)\pi_q .
\]
Since $\sum_q\pi_q^2+\sum_q o(\pi_q)\to0$, independence shows that
the two squared norms and the inner product in the expansion of
\eqref{eq:product} all tend to $e^{a^2\lambda}$.
\end{proof}

\subsection{A single function for all lengths}
\begin{proof}[Proof of Theorem~\ref{thm:polynomial}]
Fix a cover of cost $m$ as in Section~\ref{sec:poisson}.
Index its terms by $\ell$, with positions $i_\ell$, parameters
$a_{\ell r}$ and suffix functions $b_\ell$. Choose $A\ge1$ at
least as large as every $a_{\ell r}$. Take $\mathcal Q$ from
Proposition~\ref{prop:local} and $S'$ from Lemma~\ref{lem:tail}.

\step{Moduli and lengths}
Let $0<\epsilon<1$ tend to zero. Discard the finitely many moduli
specified by Lemma~\ref{lem:tail} for this $\epsilon$ and all
$q\le\epsilon^{-1}$.
Starting with $N_0=0$, choose successively
\[
  \mathcal I_1,\ N_1,\ \mathcal I_2,\ N_2,\ \ldots,\ \mathcal I_D,\ N_D ,
\]
where the $\mathcal I_r$ are disjoint finite sets of remaining moduli.
Once $N_{r-1}$ is fixed, choose $\mathcal I_r$ so that
\begin{equation}\label{eq:choose}
 \left|\sum_{q\in\mathcal I_r}\pi_q-\lambda_r\right|<\epsilon,
 \qquad
 \PP\{\exists k\le N_{r-1}:X_r^*(x+a_k)\ne X_r^*(x)\}<\epsilon,
\end{equation}
where $X_r^*=X_{\mathcal I_r}$ and shifts act in every coordinate.
Indeed, for a fixed integer $h$, telescoping \eqref{eq:rare} gives
\[
 \PP\{\xi_q(x+h)\ne\xi_q(x)\}
 \le |h|\,\m_q(E_q\triangle(E_q+1))=o_h(\pi_q).
\]
On a sufficiently far tail, $\pi_q<\epsilon$ and the sum of these
bounds over the finitely many $h=a_k$, $k\le N_{r-1}$, is below
$\epsilon\pi_q/(\lambda_r+\epsilon)$. Take unused moduli there until
their total measure first reaches $\lambda_r$. A union bound gives
\eqref{eq:choose}.
Write $\mathcal J_r=\bigcup_{i\le r}\mathcal I_i$. Choose
$N_r\in S'$ greater than $N_{r-1}$ and so large that
\begin{equation}\label{eq:dist}
 |\sigma_{N_r,\mathcal J_r}-\nu_{\mathcal J_r}|_1<\epsilon .
\end{equation}
Here $\mathcal J_r$ is fixed before applying Lemma~\ref{lem:tail}.

\step{The input}
Identify $G_Q=G_{\mathcal J_D}$ by the Chinese remainder theorem, with
$Q=\prod_{q\in\mathcal J_D}q$. Put
\[
 U_\ell^*=\prod_{r\le i_\ell}\prod_{q\in\mathcal I_r}
                 u_{q,a_{\ell r}},\qquad
 g(x)=\sum_\ell U_\ell^*(x)b_\ell(X_{>i_\ell}^*(x)).
\]
By Lemma~\ref{lem:poisson} and independence, the joint law of
$X^*=(X_1^*,\ldots,X_D^*)$ tends in total variation to that of
$(X_1,\ldots,X_D)$. Each $U_\ell^*$ has mean one and is independent
of its bounded suffix. Consequently $\int g\,d\m_Q\to m$.

\step{The averages}
For each $j$ let $g_j$ be the sum defining $g$ restricted to
$i_\ell\le j$. Freeze all coordinates after group $j$ and set
\[
 W_j(x)=\sum_{z\in G_{\mathcal J_j}}\sigma_{N_j,\mathcal J_j}(z)
                g_j(x_{\le j}+z,x_{>j}) .
\]
By \eqref{eq:choose}, outside a set of measure at most $D\epsilon$,
the first $N_j$ shifts preserve all counts after group $j$ for every
$j$ simultaneously. There $0\le g_j\le g$ gives
\[
 \max_{1\le i\le D}|A_{N_i}g|\ge A_{N_j}g\ge A_{N_j}g_j=W_j
 \qquad(1\le j\le D).
\]
Replace $\sigma_{N_j,\mathcal J_j}$ by $\nu_{\mathcal J_j}$ to obtain $Y_j$.
By \eqref{eq:dist} and translation invariance on $G_Q$,
\[
 \norm{W_j-Y_j}_1
 \le |\sigma_{N_j,\mathcal J_j}-\nu_{\mathcal J_j}|_1\,\norm{g_j}_1
 \le \epsilon\norm{g}_1 .
\]

In $Y_j$ a term with $i=i_\ell\le j$ factors as
\begin{equation}\label{eq:three}
 \left(\prod_{r\le i}\prod_{q\in\mathcal I_r}Z_{q,a_{\ell r}}\right)
 \left(\bigotimes_{q\in\mathcal J_j\setminus\mathcal J_i}K_q\right)
          b_\ell(X_{>i}^*).
\end{equation}
The empty tensor product acts as the identity.
On the middle groups $i<r\le j$, the operator in the second
factor differs from integration in $L^2$ operator norm by at most
\[
 \sup_{q\in\mathcal Q,\,q>\epsilon^{-1}}\norm{K_q-\Pi_q}_{2\to2}=o(1).
\]
Indeed every nonconstant product character has a nonconstant
factor, and all other multipliers have modulus at most one.
Since $b_\ell$ is bounded and the first factor is independent
of the second with mean one, the replacement costs $o(1)$ in
$L^1$. Total variation convergence of the middle counts then
replaces their integral by the Poisson integral, uniformly in the
later variables.

By \eqref{eq:product} the first factor differs from
$\prod_{r\le i}L_{a_{\ell r}}(X_r^*)$ by $o(1)$ in $L^1$.
For the replacement factors, \eqref{eq:choose} gives
\[
 \E L_a(X_r^*)=e^{-a\lambda_r}\prod_{q\in\mathcal I_r}(1+a\pi_q)
 \le e^{a\epsilon}\qquad (0\le a\le A).
\]
The original group factors have mean one. Telescoping over the
independent groups bounds the $L^1$ error of the product by
$e^{DA\epsilon}$ times the sum of the individual $L^1$ errors.
Summing over the finitely many terms gives
$\norm{W_j-V_j(X^*)}_1\to0$.
Since $\max_j V_j(X^*)\ge1$ at every count vector, for $0<t<1$
we obtain
\[
 \m_Q\Big\{\max_{1\le j\le D}|A_{N_j}g|\le t\Big\}
 \le D\epsilon+\frac1{1-t}\sum_{j=1}^D\norm{W_j-V_j(X^*)}_1
 \longrightarrow0 .
\]

\step{Passage to the integers}
Suppose that the maximal inequality in Theorem~\ref{thm:polynomial}
holds with a finite constant $C$. For fixed $\epsilon$, let
$f_L(x)=g(x\bmod Q)\one_{[1,LQ]}(x)$ and $B=\max_{k\le N_D}|a_k|$.
Then $\norm{f_L}_{\ell^1(\Z)}=LQ\int g\,d\m_Q$.
Since each $N_j$ belongs to $S$, for $1+B\le x\le LQ-B$ we have
\[
 A^*_S f_L(x)\ge\max_{1\le j\le D}|A_{N_j}g(x\bmod Q)|.
\]
Applying the inequality to $f_L$ and dividing by $LQ$ gives
\[
 t\left(\m_Q\Big\{\max_{1\le j\le D}|A_{N_j}g|>t\Big\}
 -\frac{2B}{LQ}\right)\le C\int g\,d\m_Q .
\]
Letting $L\to\infty$, then $\epsilon\downarrow0$ and finally $t\uparrow1$
gives $1\le Cm$. Since $m$ can be arbitrarily small by
Proposition~\ref{prop:cost}, no such $C$ exists.
\end{proof}

\section{Local estimates for polynomial averages}\label{sec:arithmetic}

Fix $A\ge1$ and either choice of $J_q$ in \eqref{eq:J}.
For $u\in\F_p$ let $e_p(u)=\exp(2\pi i u/p)$, using an integer
representative, and put
\[
 W_p(v)=p^{-1/2}\sum_{x\in\F_p}e_p(vP(x)).
\]
For all sufficiently large $p$ the Weil bound gives
$|W_p(v)|\le d-1$ for $v\ne0$ (see also \cite[Section~1]{Katz}).
Omitting $t=0$ costs at most one
in the unnormalised sum. Hence in both cases of \eqref{eq:J},
\begin{equation}\label{eq:prime-norm}
 \norm{K_p-\Pi_p}_{2\to2}\le\frac{(d-1)\sqrt p+1}{p-1}.
\end{equation}

\subsection{Translated powers}\label{subsec:powers}
\begin{proof}[Proof of Proposition~\ref{prop:local} for translated powers]
Suppose $P(X)=a(X-b)^d+c$ with $a,b,c\in\Q$ and $a\ne0$.
By Dirichlet's theorem, for each sufficiently large $l$ we can
choose $l$ new primes
$p\equiv1\bmod d$ with $p>d^{4l}$, omitting the primes at which
one of $a,b,c$ fails to be integral or $a$ is not a unit.
Let $q$ be the product of these $l$ primes and put
\[
 R_p=P(\F_p)=c+a\{t^d:t\in\F_p\},\qquad
 R=\prod_{p\mid q}R_p,\qquad
 \alpha=\m_q(R)=d^{-l}\prod_{p\mid q}\left(1+\frac{d-1}{p}\right).
\]
Since $K_q=\bigotimes_{p\mid q}K_p$, the product character argument
of Section~\ref{sec:transfer} gives
\[
 \norm{K_q-\Pi_q}_{2\to2}
 \le\max_{p\mid q}\norm{K_p-\Pi_p}_{2\to2}\longrightarrow0
\]
by \eqref{eq:prime-norm}.

Take $T_l=\lfloor d^l/l\rfloor$, $I=\{1,\ldots,T_l\}$ and
$\tau=T_l\alpha\sim1/l$. Define
\[
 X(x)=\sum_{j\in I}\one_R(j-x),\qquad
 E_q=\{x:X(x)\ge1\},\qquad \xi=\one_{E_q}.
\]
For $0\ne h\in I-I$ all prime factors of $q$ exceed $|h|$.
Thus $h$ is a unit modulo $q$.
Consider
\[
 \mathcal T_h f(x)=\frac1{|G_q^\times|}\sum_{t\in G_q^\times} f(x+ht^d).
\]
Applying the bound in \eqref{eq:prime-norm} to $hX^d$ on the units gives
$\norm{\mathcal T_h-\Pi_q}_{2\to2}\ll_d d^{-2l}$
uniformly in $h$. Since multiplication
by $t^d$ preserves $R-c$, the affine map $x\mapsto c+t^d(x-c)$
permutes $R$ and takes $R+h$ onto $R+ht^d$.
Averaging the identity
\[
 \m_q(R\cap(R+h))=\m_q(R\cap(R+ht^d))
\]
over $t\in G_q^\times$ gives
\[
 \m_q(R\cap(R+h))=\langle\one_R,\mathcal T_{-h}\one_R\rangle
       =\alpha^2+O_d(\alpha d^{-2l})=O_d(\alpha^2).
\]
Summing over distinct ordered pairs in $I$ gives
\[
 \E X=\tau,\qquad \E[X(X-1)]=O_d(\tau^2),\qquad
 0\le X-\xi\le X(X-1).
\]
In particular $\pi_q=\E\xi=\tau+O_d(\tau^2)$.
Shifting $I$ by one gives
$\m_q(E_q\triangle(E_q+1))\le2\alpha=o(\pi_q)$, proving
\eqref{eq:rare}.

Set $v=|R|\one_I$, so $\E v=\tau$. In either case of \eqref{eq:J},
the law $\nu_q$ is supported on $R$ and each value has at most
$d^l$ preimages. Restricting the input to units may shrink the
image, but the inclusion $\operatorname{supp}\nu_q\subseteq R$ suffices.
Indeed,
\[
 0\le K_qv\le\frac{|R|d^l}{|J_q|}X
 \le\prod_{p\mid q}\left(1+\frac{d}{p-1}\right) X=(1+o(1))X .
\]
In particular $(K_qv)\xi=K_qv$. Since $K_q$ preserves the mean,
\[
 \E(K_qv-\xi)^2
 \le(1+o(1))\E X^2-2\tau+\pi_q=o(\tau).
\]
Since $A$ is fixed and $\tau\to0$, we have $A\tau\le1$ for all
sufficiently large $l$. Then $u_q=1+A(v-\tau)$ is nonnegative
and has mean one. Its error in \eqref{eq:local} is $A$ times
$(K_qv-\xi)-\E(K_qv-\xi)$. The squared error is therefore $o(\pi_q)$.
\end{proof}

\subsection{Critical classes modulo prime squares}\label{subsec:critical}
Every quadratic is a translated power. In the remaining case we
use the following estimate, proved in Section~\ref{sec:sums}.

\begin{proposition}\label{prop:small}
Let $P\in\Q[X]$ have degree $d\ge3$ and let $E/\Q$ be a finite
Galois extension. Given an integer $M\ge1$ and $\epsilon>0$, there
is a set $\mathcal P$ of primes splitting completely in $E$ with
$\sum_{p\in\mathcal P}1/p=\infty$ such that, for each $p\in\mathcal P$,
some $v\in\F_p^\times$ satisfies
\begin{equation}\label{eq:small}
                \max_{1\le m\le M}|W_p(mv)|<\epsilon .
\end{equation}
\end{proposition}

For an indicator $F$ of density $\alpha$ bounded away from zero,
\eqref{eq:prime-norm} gives $\norm{K_pF-\alpha}_2^2=O_d(1/p)$.
The sets we construct modulo $p^2$ have measure $\alpha/p$, so
\eqref{eq:local} requires a saving over this bound.

\step{Lifting representatives}
Assume henceforth in this section that $P$ is not a translated power.
Let $E$ be the splitting field of $P'$.
In the first case of \eqref{eq:J} let $c_1,\ldots,c_r$ be all the
distinct roots of $P'$ in $E$. In the second case retain only the
nonzero roots. In either case $r\ge1$, since a derivative whose
only root is zero gives $P(X)=aX^d+c$.
Set
\[
 d_i=P(c_i),\qquad
 \Delta=\{0,1\}\cup\{d_i-d_1:1\le i\le r\}\subset E .
\]
At a completely split prime $p$ fix an embedding $E\hookrightarrow\Q_p$.
Outside finitely many primes, all roots of $P'$ are integral at $p$,
distinct roots remain distinct modulo $p$, nonzero roots stay nonzero,
and the leading coefficient of $P'$ is a unit. Thus the reductions
of $c_1,\ldots,c_r$ are exactly the critical classes in $J_p$.
We use the same notation for reductions modulo $p$ and $p^2$.

\begin{lemma}\label{lem:section}
For each integer $L\ge2$ and all sufficiently large primes $p$
splitting completely in $E$, there is a section
$\sigma:\F_p\to G_{p^2}$ of reduction modulo $p$ such that
\[
 \card\{x\in\F_p:\sigma(x+\delta)\ne\sigma(x)+\delta\bmod p^2\}
 \ll_{\Delta} p/L \qquad(\delta\in\Delta).
\]
\end{lemma}
\begin{proof}
Choose a $\Z$-basis $b_1,\ldots,b_t$ of the additive subgroup of
$E$ generated by $\Delta$. Put
\[
 F_L=\left\{\sum_{j=1}^t n_j b_j:0\le n_j<L,\ n_j\in\Z\right\}.
\]
Then $|F_L|=L^t$ and $|F_L\triangle(F_L+\delta)|\ll_\Delta L^{t-1}$.
For fixed $L$ omit all primes at which a $b_j$ fails to be integral
or a nonzero element of $F_L-F_L-\Delta$ reduces to zero. Only
finitely many primes occur, as is seen by clearing denominators
and taking field norms. In particular, since $0\in\Delta$,
$F_L$ reduces injectively
to a set $F\subseteq\F_p$, and
\begin{equation}\label{eq:lift}
 f'-f\equiv\delta\bmod p,\quad f,f'\in F_L,\quad\delta\in\Delta
 \quad\Longrightarrow\quad f'-f=\delta\text{ in }E .
\end{equation}

Choose a uniformly random ordering of $\F_p$. For each $x$ let $z(x)$
be the first element of $x-F$ in this ordering. Choose once and for
all a lift $\widetilde z$ of every $z\in\F_p$ and put
\[
 \sigma(x)=\widetilde{z(x)}+f_x\bmod p^2,\qquad
 f_x\in F_L,\quad f_x\equiv x-z(x)\bmod p .
\]
The probability that $z(x)$ and $z(x+\delta)$ differ is
\[
 \frac{|(x-F)\triangle(x+\delta-F)|}{|(x-F)\cup(x+\delta-F)|}
 \ll_\Delta L^{-1},
\]
since the first element of the union is uniform on that union.
When the two elements agree, \eqref{eq:lift} gives
$f_{x+\delta}-f_x=\delta$ and hence the required equality modulo
$p^2$. Summing over $x$ and $\delta$ and taking one ordering with
at most the expected number of failures proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:local} in the remaining case]
\emph{Choice of primes.}
For $L\ge2$ put $R=L^{|\Delta|}$. Apply Proposition~\ref{prop:small}
with $M=LR$ and $\epsilon=1/L$. From the resulting set take finitely
many primes with reciprocal sum at least one, all larger than
$\max(LR,2A,d)$, the bound in Lemma~\ref{lem:section} and all
primes chosen at earlier stages. Make also the finite exclusions
above. Doing this for $L=2,3,\ldots$ gives $\sum_p1/p=\infty$ and
$L\to\infty$ along the chosen primes. The threshold for $p$ may
depend on $L$, since $M$ and $\epsilon$ are fixed at each stage.

For such a $p$ take $v$ from \eqref{eq:small}. Write $[x]_p$ for
the representative in $[0,p)$ and $|x|_p$ for the least absolute
residue. Partition $[0,1)^{|\Delta|}$ into $R$ cubes of side $1/L$.
Two of the $R+1$ points
\[
       \big([jv\delta]_p/p\big)_{\delta\in\Delta},
                     \qquad 0\le j\le R ,
\]
belong to one cube. If $k$ is the positive difference of the
indices, then $b=kv\ne0$ in $\F_p$ and
\begin{equation}\label{eq:b}
 \max_{\delta\in\Delta}|b\delta|_p\le p/L,\qquad
 \max_{1\le m\le L}|W_p(mb)|<1/L .
\end{equation}

\smallskip
\noindent\emph{The set and its projection.}
Take the section in Lemma~\ref{lem:section} and put
\[
 s=\lfloor p/A\rfloor,\qquad
 B=\{x\in\F_p:[bx]_p<s\},\qquad F=\one_B,\qquad
 \alpha=s/p,\qquad D=\sigma(B).
\]
For $\delta\in\Delta$, $|B\triangle(B+\delta)|\le2|b\delta|_p$.
If $e_\delta$ is the number of exceptions in
Lemma~\ref{lem:section}, then
\[
 |D\triangle(D+\delta)|\le
 |B\triangle(B+\delta)|+2e_\delta.
\]
Indeed, each nonexceptional $x\in B$ such that $x+\delta\in B$
gives a distinct point $\sigma(x+\delta)$ of $D\cap(D+\delta)$.
Consequently
$|D\triangle(D+\delta)|\ll_\Delta p/L$ in $G_{p^2}$.
Set
\[
 \xi_i=\one_{D-d_i},\qquad E_{p^2}=D-d_1,\qquad
 \xi=\xi_1,\qquad \pi_{p^2}=\frac{\alpha}{p}\sim\frac1{Ap}.
\]
The choice $\delta=1$ proves the translation estimate in
\eqref{eq:rare}, and $\delta=d_i-d_1$ gives
\begin{equation}\label{eq:align}
              \norm{\xi_i-\xi}_2^2\ll_\Delta \frac1{pL}.
\end{equation}
The two other assertions of \eqref{eq:rare} follow from the
choice of the primes, since $p>2A$ implies
$\alpha\ge1/(2A)$ and each stage contributes at least $1/(2A)$
to $\sum_p\pi_{p^2}$.

Let $K_p^0$ be the average in \eqref{eq:J} over all of $\F_p$.
With $\widehat F(u)=p^{-1}\sum_x F(x)e_p(-ux)$, geometric summation
gives $|\widehat F(mb)|\le1/(2|m|)$ for $0<|m|\le(p-1)/2$.
For $0<|m|\le L$, apply \eqref{eq:b} and complex conjugation.
For the remaining frequencies apply the Weil bound. Parseval's
identity and $\sum_{m>L}m^{-2}\le1/L$ give
\begin{equation}\label{eq:fourier}
 p\norm{K_p^0F-\alpha}_2^2
 =\sum_{0<|m|\le(p-1)/2}|\widehat F(mb)|^2|W_p(mb)|^2
 \le L^{-2}+\frac{(d-1)^2}{2L}.
\end{equation}
Since $\norm{K_pF-K_p^0F}_\infty\le 2/p$ in either
case, we also have $\norm{K_pF-\alpha}_2=o(p^{-1/2})$.

\smallskip
\noindent\emph{The average modulo $p^2$.}
Write $h=|J_p|$, so that $|J_{p^2}|=ph$. A class $t\in J_p$ has
$p$ lifts $t+pu$, and
\[
 P(t+pu)\equiv P(t)+puP'(t)\pmod{p^2}.
\]
For $P'(t)\ne0\bmod p$ these values run once through the entire
fibre above $P(t)$. For $t=c_i\bmod p$ all the values are $d_i\bmod p^2$,
as is seen by taking the lift $c_i$. The average of $\one_D$ on
a fibre above $x$ is $F(x)/p$. Viewing functions on $\F_p$ as
functions on $G_{p^2}$ by reduction, we obtain the identity
\begin{equation}\label{eq:critical}
 K_{p^2}\one_D=\frac1p K_pF
    -\frac1{ph}\sum_{i=1}^r F(\,\cdot+d_i)
    +\frac1h\sum_{i=1}^r\xi_i .
\end{equation}
We count each distinct critical input once, even for a multiple
root of $P'$. Equal critical values contribute with their full
multiplicities to both sums. For unit inputs we omit the class
$t=0$ regardless of its image. For example, for $P(X)=X^3+X^2$
and $p>3$, only $-2/3$ remains critical among the units. For
$P(X)=(X^2-1)^2$ and $p>2$, both $1$ and $-1$ remain and each
contributes the critical value zero.

Take
\[
             u_{p^2}=1+\frac{Ah}{r}\left(\one_D-\frac{\alpha}{p}\right).
\]
This function has mean one and is nonnegative since $A\alpha\le1$
and $h\le p$. By \eqref{eq:critical},
\begin{align*}
 &K_{p^2}u_{p^2}-1-A(\xi-\pi_{p^2})\\
 &\quad=\frac Ar\left[
     \frac hp(K_pF-\alpha)
    -\frac1p\sum_{i=1}^r\big(F(\,\cdot+d_i)-\alpha\big)
    +\sum_{i=1}^r(\xi_i-\xi)\right].
\end{align*}
When $A=1$ we have $F\equiv1$, so the first two terms vanish.
In general the three terms in brackets have squared $L^2$-norms bounded,
respectively, by
\[
 O_d\bigl((pL)^{-1}+p^{-2}\bigr),\qquad
 O_d(p^{-2}),\qquad O_P\bigl((pL)^{-1}\bigr).
\]
These follow from \eqref{eq:fourier} and the $2/p$ estimate, from
$0\le F\le1$, and from \eqref{eq:align} and Cauchy--Schwarz,
respectively.
Since $\pi_{p^2}=\alpha/p\ge 1/(2Ap)$, we conclude that
\[
 \frac{\norm{K_{p^2}u_{p^2}-1-A(\xi-\pi_{p^2})}_2^2}{\pi_{p^2}}
 \ll_{P,A}\frac1L+\frac1p\longrightarrow0 .
\]
This is \eqref{eq:local}.

Finally, for a character of order $p^2$ the sum over the lifts
vanishes on every noncritical class, giving a multiplier of
modulus at most $r/h$. For a character of order $p$ use
\eqref{eq:prime-norm}. This proves \eqref{eq:mix}.
\end{proof}

\section{Simultaneously small complete sums}\label{sec:sums}

To prove Proposition~\ref{prop:small}, write
$P(X)=\sum_{j=0}^d a_jX^j$, with $a_d\ne0$. Consider the homogeneous
polynomial
\[
                H(y,t)=\sum_{j=0}^d a_jy^jt^{d-j}.
\]
At $t=0$ the polynomial in $y$ is $a_dy^d$. For $t\ne0$ we have
$H(tx,t)=t^dP(x)$. We first choose primes for which the monomial
at zero has small sums. We then show that a positive proportion
of the parameters $t$ give traces close to those at zero.

\subsection{The leading monomial}
\begin{lemma}\label{lem:monomial}
Let $d\ge3$ be an integer, let $a_d\in\Q\setminus\{0\}$ and let
$E/\Q$ be a finite Galois extension. For each integer $M\ge1$
and each $\eta>0$ there is a set of primes splitting completely
in $E$, with divergent reciprocal sum, such that for each of them
some $c\in\F_p^\times$ satisfies
\[
 \max_{1\le m\le M}
 \left|p^{-1/2}\sum_{y\in\F_p}e_p(mc a_d y^d)\right|<\eta .
\]
\end{lemma}

\begin{proof}
Put $\zeta_n=\exp(2\pi i/n)$ and $K=\Q(\zeta_d)$.
Choose a finite Galois extension $L/\Q$ containing $E$, $\zeta_{2d}$
and a $d$th root of each $m=1,\ldots,M$. We omit primes ramified
in $L$, those dividing $dM!$ and those at which $a_d$ is not a unit.

\smallskip
\noindent\emph{Jacobi sums.}
At a prime ideal $\mathfrak p$ of $K$ of norm $q$ above $p$, let
$\chi$ be the character of $\F_q^\times$ with values in the $d$th
roots of unity specified by
$\chi(x)\equiv x^{(q-1)/d}\pmod{\mathfrak p}$.
Put $\chi(0)=0$ and define
\[
 G_a=-\sum_{x\in\F_q^\times}\chi^a(x)
              e_p(\tr_{\F_q/\F_p}x),\qquad
 g_a=G_a/\sqrt q\qquad (1\le a<d).
\]
Then $|g_a|=1$. For $1\le a\le d-2$ put
\begin{equation}\label{eq:jacobi}
 R_a(\mathfrak p)=\frac{g_1g_a}{g_{a+1}}
    =-\frac{J_a(\mathfrak p)}{\sqrt q},\qquad
 J_a(\mathfrak p)=\sum_{x\in\F_q}\chi(x)\chi^a(1-x).
\end{equation}
The identity follows by grouping the terms of $G_1G_a$ according
to the sum of their arguments. The terms with sum zero cancel
since $\chi^{a+1}$ is nontrivial.

Each $R_a$ extends multiplicatively to a unitary Hecke character
of $K$. Indeed, apply Kubert and Lichtenbaum
\cite[Proposition~1.2 and Theorem~1.5]{KL} with the single modulus
$d$ and formal sum $[1]_d+[a]_d-[a+1]_d$. The sum of the indices
with their signs is zero, so this is of Weil type. With their
minus sign in the Gauss sums the value is $G_1G_a/G_{a+1}$.
Dividing by the square root of the ideal norm gives \eqref{eq:jacobi}.

\smallskip
\noindent\emph{The joint distribution.}
Pull the $R_a$ back to $L$ by the ideal norm $N_{L/K}$, and let
$\Psi$ be the vector of the resulting Hecke characters. Denote by
$D$ the closure of the image under $\Psi$ of the group of fractional
ideals supported outside the excluded primes. This is a compact
subgroup of $(S^1)^{d-2}$, where $S^1$ is the complex unit circle.
For $s\downarrow1$ we have weak convergence to Haar probability
$\mu_D$ on $D$,
\begin{equation}\label{eq:haar}
 \frac1{\log(1/(s-1))}
    \sum_{\mathfrak P}(N\mathfrak P)^{-s}\delta_{\Psi(\mathfrak P)}
             \longrightarrow\mu_D .
\end{equation}
The sum runs over the remaining prime ideals of $L$.
Indeed, testing against a Laurent monomial $z^{\mathbf n}$ gives
the trivial character if it is one on $D$ and a nontrivial unitary
Hecke character otherwise. By Ramakrishnan and Valenza
\cite[Proposition~7-31(i)--(ii)]{RV} the limits are one and zero,
respectively, as for Haar measure. Laurent polynomials are dense
in $C(D)$. Prime ideals of residue degree at least two contribute
at most $[L:\Q]\sum_p p^{-2s}=O(1)$ before normalisation.
Thus \eqref{eq:haar} holds for degree-one primes alone. The
underlying rational primes split completely in $L$ since they
are unramified and $L/\Q$ is Galois.

\smallskip
\noindent\emph{The diagonal circle.}
We claim that $(z,\ldots,z)\in D$ for every $z\in S^1$.
Fix a remaining prime ideal $\mathfrak P$ of degree one above $p$
and let $\mathfrak p=\mathfrak P\cap\mathcal O_K$. Then
$N_{L/K}\mathfrak P=\mathfrak p$. Write $u=(p-1)/d$. For every
$1\le a\le d-2$,
\[
 J_a(\mathfrak p)\equiv\sum_{x\in\F_p}x^u(1-x)^{au}
             =0\pmod{\mathfrak p},
\]
because all exponents lie between $u$ and $(a+1)u<p-1$.
Since $J_a\overline{J_a}=p$ and both factors are algebraic
integers, the valuation of $J_a$ at $\mathfrak p$ is exactly one.
Here $p$ is unramified. Extend this valuation to $K(\sqrt p)$ with
$v(p)=1$. Then $v(R_a(\mathfrak p))=1/2$ for every $a$.
If a Laurent monomial with exponents $n_a$ is identically one on
$D$, evaluating it at $\Psi(\mathfrak P)$ gives
$\sum_a n_a=0$. Hence it is identically one on the diagonal circle.
Since characters of the compact quotient $(S^1)^{d-2}/D$ separate
points, the diagonal circle is contained in $D$.

\smallskip
\noindent\emph{Cancellation.}
Choose
\[
 h_a=\exp\left(\frac{\pi i(d-2a)}{d-1}\right)\quad(1\le a<d),
 \qquad z=\exp\left(\frac{\pi i d}{d-1}\right).
\]
These numbers satisfy
\[
 \sum_{a=1}^{d-1}h_a=0,\qquad h_1h_{d-1}=1,\qquad
 h_1h_a/h_{a+1}=z\quad(1\le a\le d-2).
\]
For the primes of degree one under consideration, $p\equiv1\bmod 2d$,
so $g_1g_{d-1}=\chi(-1)=1$. If every $R_a(\mathfrak p)$ is
sufficiently close to $z$, there exists a $d$th root of unity
$\omega$ with
\[
                   \max_{1\le a<d}|g_a-\omega^a h_a|<\eta/d .
\]
Indeed, at exact equality the ratios force
$g_a/h_a=(g_1/h_1)^a$ by induction, and the endpoint product forces
$(g_1/h_1)^d=1$. The approximation follows by compactness.

The required open neighbourhood in $D$ has positive Haar measure,
so by \eqref{eq:haar} its degree-one prime ideals have divergent
sum of reciprocal norms. Otherwise their normalised mass would
tend to zero. At most $[L:\Q]$ lie above each $p$, so the rational
primes also have divergent reciprocal sum. Choose $c$ with
$\chi(ca_d)=\omega$. Each $m\le M$ is a $d$th power modulo $p$,
so $w=mc a_d$ satisfies $\chi(w)=\omega$. On $\F_p^\times$ the
number of $d$th roots of $x$ is $\sum_{a=0}^{d-1}\chi^a(x)$.
The trivial character contributes $-1$, cancelling the term at
$y=0$. With our sign convention for $G_a$ we obtain
\begin{align*}
 p^{-1/2}\sum_{y\in\F_p}e_p(wy^d)
 &=-\sum_{a=1}^{d-1} g_a\chi(w)^{-a}\\
 &=-\sum_{a=1}^{d-1}(g_a-\omega^a h_a)\omega^{-a}.
\end{align*}
The absolute value is less than $(d-1)\eta/d<\eta$, uniformly
for $1\le m\le M$.
\end{proof}

\subsection{Traces near a prescribed fibre}\label{subsec:fibre}

\begin{lemma}\label{lem:fibre}
Fix positive integers $r,M,b$ and a real number $\eta>0$.
For each prime $p$ choose a prime $\ell\ne p$ and a field
isomorphism $\iota:\overline{\Q}_\ell\xrightarrow{\sim}\C$
as in \cite[(0.2)]{Deligne}. Let $\mathcal F_1,\ldots,\mathcal F_M$
be lisse $\overline{\Q}_\ell$-sheaves of rank $r$ on
$\mathbb A^1_{\F_p}$, pointwise $\iota$-pure of weight zero,
with all breaks at infinity at most $b$. Write $S_m(t)$ for the
trace of geometric Frobenius at $t$ on $\mathcal F_m$, viewed in
$\C$ via the same $\iota$. There are constants $\kappa>0$ and $p_0$
depending only on $r,M,b,\eta$ such that for $p>p_0$ and $t_0\in\F_p$,
\[
 \card\{t\in\F_p:\max_{1\le m\le M}|S_m(t)-S_m(t_0)|<\eta\}
                 \ge \kappa p.
\]
\end{lemma}

\begin{proof}
We use $\iota$ to extend scalars to $\C$.
Let $H$ and $G$ be the arithmetic and geometric monodromy groups of
$\bigoplus_m\mathcal F_m$, respectively. Thus they are the Zariski
closures of the corresponding fundamental group images, and $G$
is normal in $H$. By purity the identity component of $G$ is
semisimple \cite[\S3.2]{GKM}.
In particular the geometric action is completely reducible
(see also \cite[(3.4.1)(iii)]{Deligne}). We impose no reductivity
assumption on $H$. Let $A_0$ be the image of geometric
Frobenius at $t_0$, and let $B$ be its semisimple part.
By Jordan decomposition, $B\in H$. All eigenvalues of $B$ have
modulus one, so its powers have compact closure.

Choose a maximal compact subgroup $L_0$ of $H(\C)$ containing $B$.
Such a subgroup exists by \cite[Theorem~D.2.8]{Conrad}, as a
complex algebraic group has finitely many connected components.
Then $K=L_0\cap G(\C)$ is maximal compact in $G(\C)$. Indeed,
a maximal compact subgroup of $G(\C)$ can be conjugated into
$L_0$ by an element of $H(\C)$. By normality its conjugate remains
maximal compact in $G(\C)$ and is contained in $K$.
Thus $K$-invariants and $G$-invariants of algebraic representations
coincide \cite[\S3.2]{GKM}.
Choose $L_0$-invariant Hermitian forms on each summand, so that
$L_0\subseteq U(r)^M$. For $Y\in U(r)^M$ put
\[
 T(Y)=(\tr Y_1,\ldots,\tr Y_M),\qquad
 S(t)=(S_1(t),\ldots,S_M(t)).
\]
In particular $T(B)=S(t_0)$.

We claim that for a polynomial $Q$ in $M$ complex variables and
their conjugates,
\begin{equation}\label{eq:moments}
 \frac1p\sum_{t\in\F_p}Q(S(t))=
      \int_K Q(T(Bk))\,dk+O_{Q,r,M,b}(p^{-1/2}),
\end{equation}
where $dk$ is Haar probability. The implied constant is uniform for
polynomials of bounded degree with bounded coefficients.
It suffices to treat the monomial $\prod_m z_m^{u_m}\bar z_m^{v_m}$.
By purity the trace on a dual is the complex conjugate of the
trace. Consider
\[
 \mathcal V=\bigotimes_{m=1}^M
 \left(\mathcal F_m^{\otimes u_m}\otimes
       (\mathcal F_m^\vee)^{\otimes v_m}\right),
 \qquad R=\operatorname{rank}\mathcal V=r^{\sum_m(u_m+v_m)} .
\]
This sheaf is pointwise $\iota$-pure of weight zero. Its breaks at infinity are at
most $b$, since the higher ramification groups above $b$ act
trivially on each factor.

Let $V$ be the corresponding representation space.
On the geometric affine line, $H_c^0=0$ and $H_c^2=V_G(-1)$,
where $V_G$ denotes geometric coinvariants. By the
Grothendieck--Ogg--Shafarevich formula
\cite[\S2.3.1]{GKM},
\[
 \dim H_c^1=\dim H_c^2-R+\operatorname{Swan}_\infty(\mathcal V)
 \le bR.
\]
The trace formula \cite[\S2.3.2]{GKM} and Deligne's weight bound
\cite[(3.3.1) and (3.3.10)]{Deligne} therefore give
\[
 \left|\frac1p\sum_t Q(S(t))-\tr(A_0\mid V_G)\right|
             \le bR\,p^{-1/2}.
\]
The Tate twist in $H_c^2$ supplies the factor $p$ cancelled
by the normalisation. Any two degree-one geometric Frobenius lifts
differ by a geometric element and hence act identically on $V_G$.
Complete reducibility for $G$ makes the canonical map $V^G\to V_G$
an isomorphism. It is $H$-equivariant by normality.
Write $A_0=BU$ with $U$ unipotent and commuting with $B$.
On each $B$-eigenspace in $V^G$, the trace of $U$ is the dimension
of that eigenspace.
Taking semisimple parts preserves the trace on $V^G$, and averaging over
$K$ projects onto this space. It follows that
\[
 \tr(A_0\mid V_G)=\tr(B\mid V^G)=\int_K Q(T(Bk))\,dk .
\]
Thus the integral over $BK$ recovers the Frobenius trace on
geometric invariants, proving \eqref{eq:moments}.

We may assume $0<\eta\le1$. Write $z_0=S(t_0)$ and put
\[
 u(z)=\frac{\sum_{m=1}^M|z_m-z_{0,m}|^2}{4Mr^2},
 \qquad \rho=\frac{\eta^2}{4Mr^2}.
\]
On the polydisc $|z_m|\le r$ we have $0\le u\le1$.
If $k\in K$ and $\max_m\norm{k_m-I}_{\op}<\delta=\eta/(2r\sqrt M)$,
then $|\tr(B_mk_m)-\tr B_m|\le r\delta$ for every $m$, so
$u(T(Bk))\le\rho/4$.

With the maximum of the operator norm distances, cover $U(r)^M$
by $J=J(r,M,\eta)$ balls of radius $\delta/2$. Choosing a point
of $K$ in every ball meeting $K$ gives a cover of $K$ by at most
$J$ balls of radius $\delta$ centred in $K$. Hence the $\delta$-ball
about the identity in $K$ has Haar probability at least $1/J$.

Fix $n$ so large that $(1-\rho)^n<(1-\rho/4)^n/(4J)$.
Apply \eqref{eq:moments} to $Q(z)=(1-u(z))^n$.
Expand $u$ in the variables $z_m$ and $\bar z_m$. The sum of the
absolute values of its coefficients is at most
\[
 \frac{\sum_{m=1}^M(1+|z_{0,m}|)^2}{4Mr^2}
 \le\frac{(1+r)^2}{4r^2}\le1 .
\]
Thus the corresponding sum for $Q$ is at most $2^n$. Its degree
is at most $2n$, so the rank in each monomial estimate is at most
$r^{2n}$. The total error in \eqref{eq:moments} is at most
$b(2r^2)^n/\sqrt p$, uniformly in the sheaves and in $t_0$.

On the identity neighbourhood above, $Q(T(Bk))\ge(1-\rho/4)^n$.
At every $t$ failing the desired inequality, $Q(S(t))\le(1-\rho)^n$,
and elsewhere $Q(S(t))\le1$. The proportion satisfying the inequality
is therefore at least
\[
 \frac{(1-\rho/4)^n}{J}-(1-\rho)^n-\frac{b(2r^2)^n}{\sqrt p}.
\]
With $J$ and $n$ fixed, take $p_0$ so large that the last term
in absolute value is at most $(1-\rho/4)^n/(4J)$ for $p>p_0$.
We may then take $\kappa=(1-\rho/4)^n/(2J)$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:small}]
Apply Lemma~\ref{lem:monomial} with $\eta=\epsilon/2$.
Discard primes $p\le\max(d,M)$, primes dividing a denominator
of $P$ and those at which $a_d$ is not a unit. For each remaining
prime $p$ with its associated $c$, define for $1\le m\le M$
\[
 F_m(y,t)=mcH(y,t),\qquad
 S_m(t)=-p^{-1/2}\sum_{y\in\F_p}e_p(F_m(y,t)).
\]
Then $|S_m(0)|<\epsilon/2$ for every $m$.

Let $\pi:\mathbb A^2\to\mathbb A^1$ be the projection onto $t$.
For an auxiliary prime $\ell\ne p$ fix a field isomorphism
$\iota:\overline{\Q}_\ell\xrightarrow{\sim}\C$. For each $m$
take the Artin--Schreier sheaf with trace $e_p(F_m)$ under
$\iota$, and put
\[
             \mathcal F_m=R^1\pi_!\mathcal L_{e_p(F_m)}(1/2).
\]
The twist is geometrically constant, with geometric Frobenius
eigenvalue $\iota^{-1}(p^{-1/2})$ at degree one.
Every fibre polynomial has degree $d<p$ and leading coefficient
$mca_d\ne0$. By Katz
\cite[Theorem~2.1, Lemma~3.2 and the discussion following it]{Katz},
applied in one variable with constant coefficient sheaf,
the only nonzero direct image with compact supports is in degree
one. It is lisse of rank $d-1$ on the entire parameter line and
pointwise $\iota$-pure of weight one before the twist, since the
same result applies over the residue field of each closed point.
Only $H_c^1$ contributes to the fibrewise trace formula, giving
the minus sign in $S_m(t)$ after normalisation. Since $F_m$ has total degree $d$ and
the slice $F_m(y,0)=mca_dy^d$ is a Dwork-regular Deligne polynomial
in one variable, \cite[Lemma~3.3]{Katz} bounds every break at
infinity by $d$. This upper bound requires Dwork regularity only
at $t=0$ and makes no smoothness assumption on the full binary form.

Apply Lemma~\ref{lem:fibre} with $t_0=0$, $r=d-1$, $b=d$ and
$\eta=\epsilon/2$. For all large chosen primes, at least $\kappa p>1$
parameters satisfy $|S_m(t)|<\epsilon$ for every $m$. Take one
with $t\ne0$. Substituting $y=tx$ gives
\[
 S_m(t)=-p^{-1/2}\sum_{x\in\F_p}e_p(mc t^dP(x))=-W_p(mc t^d).
\]
Thus $v=ct^d$ works. Removing finitely many primes preserves divergence.
\end{proof}

\section{Divergence of ergodic averages}\label{sec:ergodic}

\begin{corollary}\label{cor:bad}
Let $\A$ and $S$ be as in Theorem~\ref{thm:polynomial}. In every
ergodic measure-preserving system $(X,\mathcal B,\mu,T)$ on a nonatomic
probability space, with $T$ invertible if any $a_k<0$, there exists
$0\le f\in L^1(\mu)$ such that
\[
 \limsup_{\substack{N\to\infty\\N\in S}} A_N^T f(x)=\infty
 \quad\text{for a.e. }x,\qquad
 A_N^T f(x)=\frac1N\sum_{k=1}^N f(T^{a_k}x).
\]
\end{corollary}
\begin{proof}
For $r\ge1$ put $\delta=4^{-r}$. By Section~\ref{sec:transfer},
taking $m<\delta$ and then $\epsilon$ small, we obtain $g\ge0$ on
$G_Q$ and a nonempty finite $F\subset S$ with
$\int g\,d\m_Q<\delta$ and $\m_Q\{\max_{N\in F}A_Ng\le1/2\}<\delta$.

Put $D=\{a_k:k\le\max F\}\cup\{0\}$ and choose $E$ with
$0<\mu(E)<\delta/(\max D-\min D+1)$. The first hitting time
$\tau(x)=\min\{j\ge0:T^jx\in E\}$ is finite a.e. by ergodicity.
The set $U=\bigcup_{j=\min D}^{\max D}T^{-j}E$ has measure less than
$\delta$. For a.e. $x\notin U$ the orbit misses $E$ from time $\min D$
to time $\max D$, so $\tau(T^a x)=\tau(x)-a$ for all $a\in D$.

For $c\in G_Q$ set $h_c(x)=g(c-\tau(x))$ when $\tau(x)<\infty$
and $h_c(x)=0$ otherwise. For a.e. $x\notin U$ we have
\[
 A_N^T h_c(x)=A_Ng(c-\tau(x))\qquad (N\in F).
\]
For each $x$ with $\tau(x)<\infty$, the map $c\mapsto c-\tau(x)$
permutes $G_Q$. Averaging over $c$ gives
\[
 \E_c\norm{h_c}_1<\delta,\qquad
 \E_c\mu\{\max_{N\in F}A_N^T h_c\le1/2\}
 \le \mu(U)+\m_Q\{\max_{N\in F}A_Ng\le1/2\}<2\delta .
\]
Choose a single $c$ for which the sum of the two quantities being
averaged is less than $3\delta$, and put $h_r=h_c$. Then
$f=\sum_{r\ge1}2^rh_r$ belongs to $L^1$ since
$\sum_r 2^r\norm{h_r}_1\le3\sum_r2^{-r}$.
By Borel--Cantelli, $\sup_{N\in S}A_N^T f\ge2^{r-1}$ for all large
$r$ a.e. Each individual average is finite a.e., so the limsup
along $S$ is infinite. By Fatou's lemma and invariance,
\[
 \int_X\liminf_{\substack{N\to\infty\\ N\in S}}A_N^T f\,d\mu
 \le \liminf_{\substack{N\to\infty\\ N\in S}}\int_X A_N^T f\,d\mu
 =\norm f_1<\infty .
\]
Thus the averages diverge almost everywhere along $S$.
\end{proof}

\medskip
\noindent\begin{minipage}{\linewidth}

\smallskip
\noindent\textbf{Use of artificial intelligence.}
Yes. We test this question by AI.
\end{minipage}\par

\end{document}